\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Hamiltonian that acts locally on every state of a qubit subspace acts locally on the whole subspace},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}

\title{A Hamiltonian that acts locally on every state of a qubit subspace acts locally on the whole subspace}
\author{Vamshi Jandhyala}
\date{28 December 2026. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Let $W$ be a complex subspace of $L$ qubits, invariant under a Hermitian operator $H$. Suppose that for every state $w\in W$ there is a sum $K_w$ of single-site Hermitian operators, allowed to depend
on $w$, with $Hw=K_ww$. We prove that one such sum $K$ then works for every state of $W$ at once. This answers a 2024 Physics Stack Exchange question for every number of qubits. The proof is not formally verified; it was checked step by step in two independent AI review sessions, which are no substitute for
external refereeing, and tested numerically on subspaces of up to five qubits.
\end{abstract}

\section*{The question and the result}

Write $\mathcal H=(\mathbb C^2)^{\otimes L}$ and let $S$ be the real span of the operators $1\otimes\cdots\otimes h\otimes\cdots\otimes1$ with $h$ a Hermitian $2\times2$ matrix on one site: the
sums of single-site Hermitians, the identity included. In January 2024 the Physics Stack Exchange user user196574 asked~\cite{SE797030} the following. Let $H$ be Hermitian, $W\subseteq\mathcal H$ a
subspace with $HW\subseteq W$, and suppose that $H$ acts on each state of $W$ the way some local Hamiltonian would: for every $w\in W$ there is $K_w\in S$ with $Hw=K_ww$. Must there be a single
$K\in S$ with $Hw=Kw$ for all $w\in W$?

The pointwise condition looks weaker. For each $w$ the admissible $K_w$ form an affine space, and nothing forces these spaces to have a common point. An earlier note of the author~\cite{PST} recorded the question as open. We settle it for every number of qubits.

The case $W=\mathcal H$ follows from classical results. There the hypothesis makes the vector field $w\mapsto iHw$ tangent to the set of product states, so $e^{itH}$ maps product states to product states. A linear map with this property is a tensor product of invertible one-site maps composed with a permutation of the sites (Westwick~\cite[Theorem~3.8]{Westwick}; in the language of quantum states, Johnston~\cite[Theorem~6.1]{Johnston}). For small $t$ the permutation is the identity, and differentiating at $t=0$ shows that $H$ is a sum of one-site operators, hence $H\in S$. The content of Theorem~\ref{thm:main} is the case of an arbitrary invariant subspace, where no such structure theorem is available.

\begin{theorem}\label{thm:main}
Let $W$ be a complex subspace of $(\mathbb C^2)^{\otimes L}$, let $H=H^*$ with $HW\subseteq W$, and suppose that for every $w\in W$ there is $K_w\in S$ with $Hw=K_ww$. Then there is $K\in S$
with $Hw=Kw$ for every $w\in W$.
\end{theorem}

No regularity of the choice $w\mapsto K_w$ is assumed. The subspace must be complex: for a
real-linear $W$ the statement is a different question, not treated here.

\paragraph{Outline.} Write $h$ for the compression of $H$ to $W$ and call a site \emph{flat} if its one-site marginal is maximally mixed for every state of $W$. Section~\ref{sec:fixed} shows that
each one-site marginal rotates with a fixed generator. On the nonflat sites this pins the local terms down to rotations about the Bloch direction of each marginal, and invariant theory for
the group $\mathrm{SU}(2)$ acting on the flat sites fixes their coefficients (Section~\ref{sec:coeff}). The remaining unknown, an operator on the flat sites, is a rational function of $w$ and
$\bar w$; a field trace removes square roots, and an analysis of its possible poles shows that it depends on $w$ only through the same two-dimensional maps that govern the nonflat sites
(Sections~\ref{sec:rational} and~\ref{sec:flatterms}). Finally the sites split into groups, and a parity argument on the spectrum of a sum of Pauli $Z$ matrices shows that each group contributes
a constant scalar on $W$ (Sections~\ref{sec:join} to~\ref{sec:parity}).

\section*{Setup}

Let \(V:W\to\mathcal H\) be inclusion and let \(h=V^*HV\). Invariance
gives \(HV=Vh\). We seek a sum \(K\) of single-site Hermitians such that
\(KV=Vh\). Dimension at most one is immediate using a scalar, so assume
\(\dim W\ge 2\). Write \(\sigma=(X,Y,Z)\) for the Pauli matrices with
\(Z=\operatorname{diag}(1,-1)\), and \(E=(X+iY)/2=|0\rangle\langle1|\),
\(F=E^*\). Site operators include identities on all other sites. Call a
site \textbf{flat} if its marginal is \(I/2\) for every unit vector in
\(VW\).

All inner products are conjugate linear in their first argument. Generic
means outside the indicated proper zero sets. Polynomial identities in
\(w,\bar w\) on a nonempty open set may be used with the two sets of
variables independent, by the invertible change from real and imaginary
coordinates.

\section{Fixed rotations of the
marginals}\label{sec:fixed}

Let \(\rho_j(w)\) be the unnormalized marginal of \(Vw\) and put \[
2\rho_j(w)-\|w\|^2I=b_j(w)\cdot\sigma .
\] Each component of \(b_j\) is a Hermitian quadratic form. Along
\(w(t)=e^{ith}w\), the derivative of \(\rho_j\) is \(i[K_j,\rho_j]\) for
the \(j\)-th summand of a pointwise solution at \(w(t)\). The
commutators on other sites vanish under partial trace. Thus
\(\operatorname{Tr}(\rho_j^2)\) and \(|b_j|^2\) are constant along each
trajectory. This uses the hypothesis at the points of the trajectory \(e^{ith}w\), not only at \(w\).

We show that for each \(j\) there is a fixed Hermitian \(D_j\) with \[
\rho_j(w(t))=e^{itD_j}\rho_j(w)e^{-itD_j}. \tag{1}
\] Suppress \(j\). Index the distinct eigenvalues of \(h\) by \(i\),
with energies \(\lambda_i\). Choose a vector \(u_i\) in each eigenspace.
Expand \[
 b\left(\sum_i z_i u_i\right)=\sum_{i,k}\bar z_i z_k b_{ik},
 \qquad b_{ki}=\overline{b_{ik}}.
\] Join distinct indices when their transition form \(b_{ik}\) is not
identically zero as a function of \(u_i,u_k\). Choose the vectors
generically so every edge gives a nonzero value. Use the complex
bilinear dot product. In \(b\cdot b\) the coefficient of every monomial
of nonzero frequency is zero. In particular, for distinct indices in
each line, \[
\begin{aligned}
 b_{ij}\cdot b_{ij}&=0,\\
 b_{ij}\cdot b_{ii}=b_{ij}\cdot b_{jj}&=0,\\
 b_{ij}\cdot b_{ik}&=0\quad\text{if }2\lambda_i\ne\lambda_j+\lambda_k,\\
 b_{ik}\cdot b_{jj}+b_{ij}\cdot b_{jk}&=0 .
\end{aligned}
\] These come from \(\bar z_i^2z_j^2\), \(\bar z_i z_j\) times either
endpoint's squared modulus, \(\bar z_i^2 z_j z_k\), and
\(\bar z_i z_k |z_j|^2\).

Two nonzero orthogonal null vectors in \(\mathbb C^3\) are proportional,
since their span lies in its orthogonal complement. There is no
triangle. Indeed, with \(\lambda_i<\lambda_j<\lambda_k\) on a triangle
the third relation at \(i,k\) makes \(b_{ij},b_{ik},b_{jk}\)
proportional. Then \(b_{ij}\cdot b_{kk}+b_{ik}\cdot b_{kj}=0\) has first
term zero and second term nonzero. On a path \(i,j,k\) the last relation
now makes \(b_{ij},b_{jk}\) proportional. The third relation at \(j\)
forces \(2\lambda_j=\lambda_i+\lambda_k\) since
\(b_{ji}\cdot b_{jk}\ne0\). Hence edges oriented uphill in each
connected component have the same gap and proportional vectors.

For edges in different components, multiply their two uphill monomials.
Crossed edges are absent, so the dot product vanishes, giving
proportionality. Reversing one edge then forces equality of the gaps
since the new dot product is nonzero. Every \(b_{kk}\) is perpendicular
to each edge vector by the second and fourth relations and absence of
triangles.

The null line for any edge is independent of the choices of \(u_i,u_j\).
Indeed every value of that sesquilinear map is null. Fixing either
argument its image is a totally isotropic complex subspace, of dimension
at most one. For any two first arguments giving nonzero maps, choose a
common second argument giving nonzero values for both, so these lines
agree. The preceding relations extend by continuity. The real and
imaginary parts of a nonzero null vector are perpendicular with equal
lengths. Thus in suitable right-handed Pauli axes all diagonal terms are
along \(Z\), and the lower-left entry carries the common positive
frequency \(\delta\), choosing the axis orientation accordingly. For
example if an uphill vector in these axes is proportional to
\((1,-i,0)\), its Pauli matrix is proportional to \(X-iY=2F\), as
required. Take \(D_j=\delta |1\rangle\langle1|\) in these axes. If there
are no edges take \(D_j=0\). This proves (1).

\section{Fixing the coefficients on nonflat
sites}\label{sec:coeff}

Let \(G\) be the product of the single-site \(\mathrm{SU}(2)\) groups on
the flat sites, and \(\mathfrak f\) the real space of sums of traceless
Hermitians on those sites. Its infinitesimal actions are \(iA\) with
\(A\in\mathfrak f\). Flatness gives \[
 V^* A V=0 \qquad (A\in\mathfrak f) \tag{2}
\] by polarization.

We use the following elementary separation fact. If \(v\) has flat
marginals on those sites and \(v'\) has the same norm and the same
values of all holomorphic \(G\)-invariant polynomials, then
\(v'\in Gv\). Flat marginals say that the moment map of \(G\) vanishes at \(v\), so this is a case of the Kempf--Ness theorem~\cite{KN}; we give a direct proof. Its Haar averaging and Gaussian rescaling follow a pattern close to Franks and Walter~\cite[Proposition~3.1]{FW}, who take powers of matrix coefficients where we use an exponential.

To prove the separation fact, for \(s>0\) average \(\exp(s\langle v,gz\rangle)\) over
Haar probability on \(G\). This takes the same value at \(z=v,v'\) by
integrating the uniformly convergent power series term by term, since
each averaged power is a homogeneous invariant polynomial. If
\(v'\notin Gv\), the maximum of
\(\operatorname{Re}\langle v,gv'\rangle\) is strictly less than
\(\|v\|^2\) by compactness and equality in Cauchy--Schwarz. Thus after
dividing by \(\exp(s\|v\|^2)\) this average at \(v'\) decays
exponentially. At \(v\) the normalized average decays at most
polynomially. Here are details to control complex cancellation. The
orbit \(Gv\) is a compact smooth homogeneous manifold of real dimension
\(d\), and Haar measure pushes to its normalized induced volume by
invariance. Near \(v\) use coordinates \(z(a)=\exp(iA(a))v\), with
\(A(a)\) linear in \(a\in\mathbb R^d\) from a complement of the
stabilizer. These are local coordinates by the orbit map's constant
rank. The linear term in \(\langle v,z(a)\rangle\) vanishes by flatness,
and the quadratic term is \(-\|A(a)v\|^2/2\), negative definite. Outside
this coordinate neighborhood the real part is strictly below its
maximum. Inside, on a small ball, the normalized integrand is bounded in
modulus by \(e^{-cs|a|^2}\) for some \(c>0\). Rescaling \(a=b/\sqrt{s}\)
and applying dominated convergence, the normalized average times
\(s^{d/2}\) tends to a positive Gaussian integral times the positive
density at zero. This includes a point orbit by direct evaluation. The
contradiction proves separation.

Put \(D=\sum_j D_j\). Work on a small open ball of \(w\) where every
nonflat \(b_j\) is nonzero, and put \[
 N_j(w)= b_j(w)\cdot\sigma/|b_j(w)| \quad (j\text{ nonflat}).
\] The curve \(v(t)=e^{-itD}V e^{ith}w\) has fixed marginals. Its
derivative at each \(t\) is \(iK v(t)\) for a local Hermitian \(K\), by
conjugating a pointwise solution and subtracting \(D\). Each summand
commutes with its fixed marginal. Therefore \[
 K=c_0 I+\sum_{j\text{ nonflat}} c_j N_j(w)+A,\qquad A\in\mathfrak f ,
\] with real coefficients, possibly depending on \(w,t\).

For fixed \(w\), take a homogeneous holomorphic \(G\)-invariant
polynomial \(P\) of weight \(\alpha\) under the commuting operators
\(I,N_j(w)\). This means \[
 P\left(e^{i(s_0I+\sum s_jN_j(w))}z\right)=e^{i\alpha\cdot s}P(z).
\] Such polynomials span the invariants in each degree. Indeed one can
diagonalize these commuting operators in product coordinates and split
polynomials into monomials of equal weight. The splitting preserves
\(G\)-invariance since the actions commute. Choose a basis in every
degree, varying real analytically with \(w\) after shrinking the ball.
This is done by fixing bases for the standard \(Z\) axes and
transporting them by local eigenbases of \(N_j(w)\), obtained by
projecting and normalizing fixed vectors.

Along \(v(t)\) the derivative of \(P(v(t))\) is
\(i(\alpha\cdot c)P(v(t))\), so its modulus is constant. It is a finite
exponential sum with real frequencies independent of \(w\) and real
analytic coefficients in \(w\). This follows by spectral expansion of
\(e^{-itD}\) and \(e^{ith}\). Thus it is zero or a single exponential,
since otherwise the largest difference frequency of the squared modulus
has a unique nonzero contributing pair. Choose one \(w_0\) where every
coefficient in the countable list of basis expansions that is not
identically zero is nonzero. This is possible by the Baire theorem since
the zero sets of nontrivial real analytic functions are nowhere dense.
The coefficient vector \(\mathbf t=(t_0,t_j)\) of coefficients of a
solution at \(w_0\) and time zero satisfies \(\alpha\cdot\mathbf t=k\)
for each occurring frequency \(k\). At every other \(w\) on the ball
only a subset of these equations occurs.

Consequently \(e^{-i\tau(t_0 I+\sum t_j N_j(w))}v(\tau)\) has all
invariant polynomials constant in \(\tau\). It has fixed norm, and
\(v(0)=Vw\) is flat on the required sites. The separation fact puts this
curve in \(G Vw\). The orbit of a compact group is an embedded submanifold whose tangent space at \(Vw\) is \(\{iA\,Vw:A\in\mathfrak f\}\), so the velocity of this smooth curve at \(\tau=0\) lies there. Differentiating at zero gives, for every \(w\) on the
ball, \[
 Vh w=\left(D+t_0 I+\sum_{j\text{ nonflat}}t_j N_j(w)+M(w)\right)Vw,
 \qquad M(w)\in\mathfrak f. \tag{3}
\] Only the last summand is still unspecified.

\section{A rational identity}\label{sec:rational}

\subsection{Removing ambiguity on flat
sites}

Use the Hilbert--Schmidt inner product on the operator space, and
complexify real spaces of Hermitians by allowing complex coefficients.
Define \[
 \mathfrak k=\{A\in\mathfrak f:AV=0\},\qquad
 \mathfrak m=\{A\in\mathfrak f:A\perp\mathfrak k,\ [A,\mathfrak k]=0\}.
\] We claim that generically the complex kernel of \(A\mapsto AVw\) on
\(\mathfrak f_{\mathbb C}\) is exactly \(\mathfrak k_{\mathbb C}\). For
every \(w\) this kernel is closed under adjoint, since \[
 \|A^*Vw\|^2-\|AVw\|^2=\langle Vw,[A,A^*]Vw\rangle=0
\] by (2). In a fixed Hermitian basis the kernel is thus invariant under
ordinary conjugation. On a ball of maximal rank it has a basis obtained
by choosing free coordinates and solving a nonsingular minor. Setting
the free coordinates to real coordinate vectors gives holomorphic
solutions that are real by uniqueness under conjugation. They are
constant. A constant operator killing \(Vw\) throughout a ball kills
\(V\) by linearity. This proves the claim, since the maximal rank is
generic.

Shrink the ball to have this rank. Subtract from \(M(w)\) its projection
on \(\mathfrak k\). For \(A\in\mathfrak k\), commuting \(A\) through (3)
shows \([A,M(w)]Vw=0\), using \(AVh=0\). Hence
\(i[A,M(w)]\in\mathfrak k\). It is also orthogonal to \(\mathfrak k\) by
cyclicity of trace, since
\(i[\mathfrak k,\mathfrak k]\subseteq\mathfrak k\). Thus
\(M(w)\in\mathfrak m\). We will use that \(\mathfrak m_{\mathbb C}\) is
closed under commutators, by the Jacobi identity and trace cyclicity.

Write \[
 J(w):\mathfrak m_{\mathbb C}\to\mathcal H,\qquad A\mapsto AVw.
\] This has a left inverse \(L(w)\) rational in \(w\) alone, by a
generically nonsingular minor. Take \(L\) homogeneous of degree \(-1\)
by using that minor. All statements with zero-dimensional spaces have
their evident empty-map interpretation.

\subsection{Eliminating radicals and factoring
directions}

In (3), \(M\) is uniquely given by applying \(L(w)\) to the residual
vector after subtracting the specified terms. Thus it belongs to the
field obtained from \(\mathbb C(w,\bar w)\) by adjoining the square
roots \(|b_j(w)|\), interpreted as real analytic germs. Apply the
normalized field trace to the base field entry by entry in (3). Every
irrational inverse square root has trace zero by its quadratic minimal
polynomial and transitivity of trace, whether or not the roots are
independent. This discards all terms having irrational lengths. The new
\(M\) is rational and still Hermitian on the real locus. Indeed the
trace commutes with conjugation exchanging \(w,\bar w\) and fixing the
real square-root germs, as is also seen by conjugating a multiplication
matrix. We continue to write \(M\) for this new function.

Any remaining length is a real homogeneous quadratic polynomial \(q\) on
the ball. A rational square root of a polynomial is polynomial by
coprimality, and its square is homogeneous of degree four. Since \(q^2\)
is invariant under scalar phase and \(e^{ith}\), so is \(q\) by
continuity along the one-parameter groups. Thus \(q\) is a Hermitian
form.

For such a site the matrix \(qI+b\cdot\sigma\) has determinant zero.
Write its diagonal entries as \(f,g\) and its lower-left entry as
\(\ell\). These forms have bidegree \((1,1)\) in the independent
variables \(w,\bar w\), and \(fg=\ell\ell^*\) where star conjugates
coefficients and exchanges variable sets. If either diagonal is
identically zero the direction is constant. If \(f\) is irreducible,
\(f\) divides \(\ell\) or \(\ell^*\), so \(\ell\) and \(g\) are
proportional to \(f\), also giving constant direction. Otherwise
\(f=\beta|a(w)|^2\) for a linear functional \(a\) and a real nonzero
\(\beta\), since a reducible form of this bidegree has rank one.
Transposing the matrix if necessary gives \(\ell=\overline{a(w)}c(w)\)
with \(c\) linear, and then \(g=|c(w)|^2/\beta\). This is a signed
rank-one outer product of a linear two-vector, up to transpose. The sign
is positive because \(2q>0\) on the ball. A transpose can be removed up
to sign on the traceless part by
\(Y M_1^T Y=(\operatorname{Tr}M_1)I-M_1\) for two-by-two matrices
\(M_1\). Absorb that sign into the coefficient and use a fixed basis
change. Dependent linear forms give constant direction. In the remaining
case \[
 N_j(w)=N(Rw),\qquad
 N(u)=\frac{2uu^*}{u^*u}-I,\qquad q(w)=\|Rw\|^2,
\] with \(R:W\to\mathbb C^2\) onto (rescale the two-vector to make its
squared norm \(q\)).

Drop zero coefficients. Combine the constant directions with \(D+t_0 I\)
into \(B_0\). Group the variable sites by proportional denominators
\(q_g\), taking the same map \(R_g\) in a group since maps with the same
Gram matrix differ by a unitary on the target. Here and below \(g\) as a
subscript indexes a group of sites. Invariance of \(q_g\) implies
\([R_g^*R_g,h]=0\). Choose orthonormal eigenvectors \(x_g,y_g\) spanning
its range and diagonalizing both operators, with energies
\(\lambda_g\le\mu_g\). In target bases we can arrange \[
 R_g w=(a_g\langle x_g,w\rangle,b_g\langle y_g,w\rangle)^T,
 \qquad a_g,b_g>0 .
\] On those sites \(B_0\) acts locally by
\(d_g=\operatorname{diag}(0,\mu_g-\lambda_g)\) up to scalar. Indeed (1)
and the displayed form of \(R_g\) give the same rotation of every qubit
projection, so the two infinitesimal generators differ by a scalar.
Write \[
 S_g(P)=\sum_{j\in g} t_j P_j
\] for a traceless two-by-two matrix \(P\). All the local basis changes made in this section (conjugation by \(Y\) in the transposed case, with its sign absorbed into \(t_j\); the single-site unitaries that make the maps \(R_j\) of one group equal; the target bases of the \(R_g\)) are fixed single-site unitaries. So \(D_j\), \(B_0\), \(\mathfrak f\), \(\mathfrak k\), \(\mathfrak m\) and flatness keep their form, and we keep their names. We have obtained \[
 Vh w=\left(B_0+\sum_g S_g(N(R_gw))+M(w)\right)Vw. \tag{4}
\] Here \(B_0\) has no traceless terms on flat sites, and \(M\) takes
values in \(\mathfrak m_{\mathbb C}\) and is Hermitian on the real
locus.

\section{Controlling the flat-site
terms}\label{sec:flatterms}

The goal is to write \[
 M(w)=M_0+\sum_g T_g(N(R_gw)), \tag{5}
\] where \(M_0\in\mathfrak m\) is constant and each \(T_g\) is complex
linear from traceless two-by-two matrices into
\(\mathfrak m_{\mathbb C}\), preserving adjoints. We prove this by
studying one denominator at a time.

\subsection{The identity on a denominator's zero
set}

Put \(u=R_g w\) and use independent variables \(\zeta\) in place of
\(\bar w\), writing \(r^T=\zeta^T R_g^*\). Then \(q_g=r^Tu\). It is
irreducible by rank two and different groups have coprime denominators.
Over the field \(\mathbb C(w)\) these are distinct nonproportional
linear forms in \(\zeta\) by primitivity (or clearing denominators and
using unique factorization). Define \[
 P(u)=u(-u_2,u_1)=
 \begin{pmatrix}-u_1u_2&u_1^2\\-u_2^2&u_1u_2\end{pmatrix}.
\] It is nilpotent. On \(q_g=0\) the row \(r^T\) is a multiple of
\((-u_2,u_1)\), generically a nonzero multiple because \(R_g\) is onto.
Thus the numerator \(2ur^T-q_g I\) of \(N(u)\) there is a multiple of
\(P(u)\).

Apply \(I-J(w)L(w)\) to (4) to eliminate \(M\), then multiply by \(q_g\)
and restrict to \(q_g=0\) over \(\mathbb C(w)\). All other terms are
regular at a generic point of this hyperplane. It follows that
\(S_g(P(u))Vw\) lies in the range of \(J(w)\). Equivalently the rational
homogeneous degree-two function \[
 U_g(w)=-L(w) S_g(P(R_gw))Vw
\] satisfies \[
 \big(U_g(w)+S_g(P(R_gw))\big)Vw=0. \tag{6}
\]

\subsection{No poles from a change of
rank}

We give the needed regularity argument explicitly. On any complex affine
line \(w=w_0+z y\) where the chosen minor for \(L\) is not identically
zero, suppose \(U(z)\in\mathfrak m_{\mathbb C}\) is rational and \[
 (U(z)+Q(z))V(w_0+zy)=0,
\] where \(Q(z)\) is polynomial and acts only on nonflat sites. Then
\(U\) has no finite poles. Translate a proposed pole to \(z=0\). A
leading Laurent coefficient \(A\ne0\) of negative order would satisfy
\(AVw_0=0\), and \(A^*Vw_0=0\) by flatness. For any
\(C\in\mathfrak m_{\mathbb C}\), \[
 \langle AVy,CVw_0\rangle
 =\langle Vy,[A^*,C]Vw_0\rangle=0
\] by (2). Also \(\langle AVy,Q(z)Vw_0\rangle=0\) by commutation. Taking
the inner product with \(AVy\) and dividing by \(z\) gives \[
 \langle AVy,(U(z)+Q(z))Vy\rangle=0.
\] Its leading negative coefficient gives \(\|AVy\|^2=0\). Then \(A\)
kills the whole line, contradicting generic injectivity of \(J\) on it.
This proves the assertion.

Apply this to (6). Choose \(y\) with the minor nonzero at \(y\). On
every line \(w_0+zy\) the minor is then nonzero for large \(z\), since
the minor is homogeneous. The function \(U_g(w_0+zy)\) is polynomial in
\(z\) of degree at most two, by the absence of finite poles and
\(U_g(w_0+zy)=z^2 U_g(y+w_0/z)\) near infinity. If \(w_0\in\ker R_g\),
divide (6) along the line by \(z^2\). The new \(Q(z)=S_g(P(R_gy))\) is
constant, so \(U_g(w_0+zy)/z^2\) has no finite poles either. It follows
that \[
 U_g(w_0+zy)=z^2 U_g(y).
\] Thus \(U_g\) depends only on \(R_gw\) as a rational identity. More
explicitly choose a linear section of \(R_g\) whose image meets the set
where the minor is nonzero, and compare a generic \(y\) to the section
at \(R_gy\) using \(z=1\). On this two-dimensional section choose a
basis \(p,q\) with minor nonzero at \(q\). The polynomial \(U_g(p+zq)\)
has degree at most two. Homogeneity now gives a homogeneous quadratic
polynomial on the section. The three coefficients of \(P(u)\) in
\(u_1^2,u_1u_2,u_2^2\) form a basis of the traceless matrices, so there
is a complex linear \(T_g\) with \[
 U_g(w)=T_g(P(R_gw)).
\]

\subsection{Recovering the whole
function}

Apply \(L(w)\) to the residual in (4) to express \(M\). Over
\(\mathbb C(w)\) it is a sum of a constant in \(\zeta\) and terms with
numerators linear in \(\zeta\) divided by \(q_g\). Subtract
\(\sum_g T_g(N(R_gw))\). For each \(g\) the remaining numerator at
\(q_g=0\) vanishes by the definition of \(U_g\) and the preceding
displayed identity. A linear form vanishing on this hyperplane is
proportional to \(q_g\). Thus the difference is a rational function
\(M_0(w)\) of \(w\) alone.

For a linear map \(T\) put \(T^\sharp(P)=T(P^*)^*\). Compare the
resulting formula with its adjoint on the real locus, then use
independent \(w,\zeta\). At \(q_g=0\) the pure \(w\) and pure \(\zeta\)
terms have no pole, since \(q_g\) is irreducible of bidegree \((1,1)\).
Multiplication by \(q_g\) and restriction as before gives
\((T_g-T_g^\sharp)(P(R_gw))=0\). These matrices \(P(R_gw)\) span all
traceless matrices, so \(T_g=T_g^\sharp\). The remaining equality of
\(M_0(w)\) with a function of \(\zeta\) alone forces a constant
Hermitian \(M_0\). This proves (5).

\section{Each flat site joins at most one
group}\label{sec:join}

Put \(\widehat S_g=S_g+T_g\). Equations (4) to (6) now read \[
 \begin{aligned}
 Vh w&=\left(B+\sum_g \widehat S_g(N(R_gw))\right)Vw,\qquad B=B_0+M_0,\\
 0&=\widehat S_g(P(R_gw))Vw \quad\text{for every }g .
 \end{aligned} \tag{7}
\] The first holds wherever all denominators are nonzero and the second
everywhere, by polynomial identity.

\subsection{Nilpotent summands}

We will use this observation twice. Suppose a sum of traceless
single-site matrices kills \(Vw\) for a generic \(w\), its nonflat terms
are nilpotent, and its flat part belongs to \(\mathfrak m_{\mathbb C}\).
Then every site term is nilpotent. Indeed each traceless two-by-two
matrix is either nilpotent or diagonalizable with distinct eigenvalues.
Sum the nonnilpotent terms into \(A\) and the rest into \(C\). These
commute since their supports are disjoint, \(A\) is diagonalizable by
product bases and \(C\) is nilpotent by the multinomial expansion. On
every nonzero eigenspace of \(A\), \(A+C\) is invertible. Thus
\(AVw=0\). Now \(A\) is supported on flat sites, so it lies in
\(\mathfrak k_{\mathbb C}\) by genericity. The whole flat part is
orthogonal to \(\mathfrak k_{\mathbb C}\) and \(A\) is orthogonal to its
remaining terms by disjoint supports and tracelessness. Hence \(A=0\).

Apply this to the second equation in (7). Each site component of \(T_g\)
sends every \(P(u)\) to a nilpotent matrix, first generically and then
everywhere by polynomial identity and surjectivity of \(R_g\). The
matrices \(P(u)\) exhaust the nilpotent cone, since a nonzero traceless
nilpotent has equal image and kernel lines and scalar multiples can be
absorbed into \(u\). In Pauli coordinates an adjoint-preserving complex
linear map on a site is a real three-by-three matrix \(A\). Nilpotence
means \(z\cdot z=0\) for the complex coefficient vector \(z\), by
\((z\cdot\sigma)^2=(z\cdot z)I\). Testing \(z=e_i\pm i e_j\) shows the
columns of \(A\) are mutually perpendicular and of equal length. Hence
the map is zero or a nonzero real scalar times a proper rotation,
allowing either sign of the scalar. Proper rotations of the Pauli axes
are realized by unitary conjugation, as follows by exponentiating
\(-i\theta n\cdot\sigma/2\) for a unit axis \(n\).

\subsection{Disjointness}

For distinct \(g,l\), the commutator of the two annihilators in (7) also
kills \(Vw\). It is the commutator of their flat parts alone and lies in
\(\mathfrak m_{\mathbb C}\). Injectivity of \(J(w)\) gives zero for
generic \(w\), hence identically. Traceless terms on distinct sites are
linearly independent as subspaces, so the commutator vanishes on each
site.

If a flat site had nonzero terms for both groups, the two corresponding
matrices would be nonzero multiples of unitary conjugates of \(P(R_gw)\)
and \(P(R_lw)\) generically. Commuting nonzero two-by-two nilpotents
have the same kernel line, since each preserves the other's kernel and
has only one eigenline. Thus for fixed site unitaries \(W_g,W_l\) the
two onto maps \(W_g R_g\) and \(W_l R_l\) would be pointwise collinear.
Two such maps must be proportional. Their wedge is zero everywhere by
polynomial identity, and varying by a vector in the first kernel shows
the second kills that kernel as well. On the common two-dimensional
quotient the relative map preserves all lines, hence is scalar. This
would give proportional \(q_g,q_l\), a contradiction.

Enlarge each group to include its participating flat sites, using the
corresponding axes. Now \[
 \widehat S_g(P)=\sum_{j\in g} t_j P_j
\] with nonzero real weights, and all groups have disjoint supports.

\subsection{The constant part rotates the added sites
correctly}

For a group \(g\) put \(\Delta_g=\sum_{j\in g}(d_g)_j\) on the enlarged
group and write \(A_g(w)=\widehat S_g(P(R_gw))\). Then \[
 A_g(e^{ith}w)= e^{it(\lambda_g+\mu_g)}
                    e^{it\Delta_g} A_g(w)e^{-it\Delta_g}.
\] This follows directly from the entries of \(P\). Differentiate
\(A_g(e^{ith}w)V e^{ith}w=0\) at zero, use (7), and commute the disjoint
groups. To see the sign, denote the parenthesis in the first equation of
(7) by \(K(w)\). After dividing the derivative by \(i\), the phase term
vanishes, leaving \(([\Delta_g,A_g(w)]+A_g(w)K(w))Vw=0\). Since
\(K(w)A_g(w)Vw=0\), this gives \[
 [B-\Delta_g+\widehat S_g(N(R_gw)),A_g(w)]Vw=0. \tag{8}
\] On each nonflat site in this group the term is \(2t_j^2 P(R_gw)\)
because \([N(u),P(u)]=2P(u)\). Elsewhere on nonflat sites it is zero.

The flat part of the commutator lies in \(\mathfrak m_{\mathbb C}\).
Indeed \(M_0\) and the images of \(T_g\) do, and on each added site the
projection of \(\mathfrak k\) is zero. To see the latter, each element
of \(\mathfrak k\) commutes with all images of \(T_g\), hence its local
term commutes with all traceless two-by-two matrices by the nonzero
scaled rotation just proved. That local term is traceless, hence zero.
Thus arbitrary traceless terms on these added sites also belong to
\(\mathfrak m_{\mathbb C}\).

By the observation in 5.1 every site term of (8) is nilpotent for
generic \(w\). On an added site write \(C\) for the local Hermitian term
of \(B-\Delta_g\). In a basis with \(R_gw\) along the first coordinate,
\(P(R_gw)\) is a nonzero multiple of \(E\). The local commutator is
therefore a nonzero scalar multiple of \[
 [C+t_j Z,E]=
 \begin{pmatrix}
 -C_{21}&C_{11}-C_{22}+2t_j\\0&C_{21}
 \end{pmatrix}.
\] Nilpotence forces \(C_{21}=0\). Hence \(C\) preserves the line of
\(R_gw\) for generic \(w\) and thus every line, so \(C\) is scalar.

\section{Isolating equal weights}

There is a useful consequence of differentiating the annihilator
identity repeatedly. Fix an enlarged group \(g\), put \(u=R_gw\), and
define for \(k\ge1\) \[
 A_k(w)=\sum_{j\in g} t_j^k P(u)_j .
\] We claim \(A_k(w)Vw=0\) for every \(k\). This holds for \(k=1\) by
(7). Each \(A_k\) has exactly the same transformation law under
\(e^{ith}\) as \(A_g\) in Section 5.3, since only the constant weights
have changed. If the assertion holds at \(k\), differentiating as in (8)
yields \[
 0=[B-\Delta_g+\widehat S_g(N(u)), A_k(w)]Vw
   =2 A_{k+1}(w)Vw .
\] Here \(B-\Delta_g\) commutes with every site term of \(A_k\) by
Section 5.3, and \([N(u),P(u)]=2P(u)\). This calculation holds on the
open set of nonzero denominators, so the polynomial identity holds
everywhere.

Let \(s\) range over the distinct weights in the group, and write
\(S_s(Q)=\sum_{j\in g:\,t_j=s}Q_j\) for an \textbf{unweighted} sum. For
\(r\) distinct weights the equations at \(k=1,\ldots,r\) have
coefficient matrix \((s^k)_{k,s}\) on the vectors \(S_s(P(u))Vw\). This
is an invertible Vandermonde matrix times a diagonal matrix of the
nonzero weights. Consequently \[
 S_s(P(R_gw))Vw=0\qquad\text{for all }w\text{ and each }s. \tag{9}
\]

\section{Parity forces a constant
solution}\label{sec:parity}

Fix one such subset of \(n\) sites of equal weight. Put \(E'=S_s(E)\),
\(F'=S_s(F)\) and \(Z'=S_s(Z)\). Operators on distinct sites commute, so
\[
 [E',F']=Z',\qquad [Z',E']=2E',\qquad [Z',F']=-2F'.
\] Choose any linear right inverse \(R_g^+\) of \(R_g\) and write
\(\xi=V R_g^+ e_1,\ \eta=V R_g^+ e_2\) for the standard basis
\(e_1,e_2\) of \(\mathbb C^2\). For \(w=R_g^+(\alpha,\beta)^T\) equation
(9) says \[
 (\alpha^2 E'-\alpha\beta Z'-\beta^2 F')(\alpha\xi+\beta\eta)=0 .
\] Comparing the four coefficients gives \[
 E'\xi=F'\eta=0,\qquad E'\eta=Z'\xi,\qquad F'\xi=-Z'\eta. \tag{10}
\] The commutators give two expressions for each of the following
vectors. \[
\begin{aligned}
 Z'\xi &= E'F'\xi=-E'Z'\eta=-(Z'-2I)Z'\xi,\\
 -Z'\eta &= F'E'\eta=F'Z'\xi=-(Z'+2I)Z'\eta .
\end{aligned}
\] Thus \(Z'(Z'-I)\xi=0\) and \(Z'(Z'+I)\eta=0\). The spectrum of \(Z'\)
is \(n,n-2,\ldots,-n\) by the product basis. Write \(\epsilon_n=0\) for
even \(n\) and \(1\) for odd \(n\). Parity forces \[
 Z'\xi=\epsilon_n\xi,\qquad Z'\eta=-\epsilon_n\eta .
\] By (10), for every traceless two-by-two \(Q\) this gives \[
 S_s(Q)V R_g^+=\epsilon_n V R_g^+ Q ,
\] as one checks on \(E,F,Z\).

For \(w_0\in\ker R_g\), subtract (9) at \(w\) from (9) at \(w+w_0\).
This shows \(S_s(P(u))Vw_0=0\) for every \(u\), so \(S_s(Q)Vw_0=0\) for
every traceless \(Q\) by spanning. If \(n\) is odd, \(Z'\) is invertible
and therefore \(\ker R_g=0\). If \(n\) is even the subset annihilates
the image of the section as well. In either case, using \(N(u)u=u\) for
\(u\ne0\), we obtain \[
 S_s(N(R_gw))Vw=\epsilon_n Vw \qquad (R_gw\ne0).
\]

Restore the group index and let \(n_{g,s}\) be the size of the subset in
\(g\) of weight \(s\). Substitution into (7) gives a single local
Hermitian \[
 \boxed{\displaystyle K=B+\left(\sum_g\sum_s s\,\epsilon_{n_{g,s}}\right) I .}
\] Indeed \(KVw=Vh w\) on the nonempty open set where all denominators
are nonzero, hence by linearity on all of \(W\). If there are no groups
the sum is empty. The identity operator itself is single-site, so
\(K\in S\). This proves the claim.

\section*{How the proof was checked}

The theorem is not formally verified; a Lean formalisation would need invariant theory of compact groups, field traces of radical extensions and Laplace asymptotics on orbits, much of which is
not available in Mathlib. Instead it was checked three ways, none of them external refereeing. Two independent AI review sessions (OpenAI's Codex and Anthropic's Claude Fable, each given only the statement and the proof) went through it
step by step; neither found a wrong step, and the second suggested the four additions now made in the text (the Kempf--Ness remark, the tangent space of the orbit, the paragraph fixing local
bases, and the remark on trajectories). The author's assistant (Claude Opus) read Sections~\ref{sec:coeff}, \ref{sec:rational} and \ref{sec:flatterms}, which carry the analytic and
algebraic weight, line by line. And the statement was tested numerically. The shipped program \texttt{verify/check.py} runs 399 test cases on one to five qubits (with repeated subspaces; 302 have solutions beyond
scalars). For each it compares the space of Hermitian $h$ that pass the pointwise test at the basis vectors and at random vectors of $W$ with the space
$\{V^*KV:K\in S,\ KW\subseteq W\}$, where $V$ is an isometry onto $W$, and finds no mismatch. It also confirms that random samples alone would report a false mismatch for one qubit
with the $Y$ term removed from $S$, so the comparison can fail.

\section*{Acknowledgements and AI use}
The question is due to user196574 on Physics Stack Exchange. The mathematics, the programs and the text were produced with AI assistance. OpenAI's Codex found the proof. Codex and Anthropic's
Claude Fable (Fable 5.2) checked it in separate review sessions; Codex therefore both found and reviewed the proof. Anthropic's Claude (Opus 5.5) checked the central sections, added the four clarifications suggested by Fable and drafted the text. The author
takes responsibility for the content.


\begin{thebibliography}{9}\sloppy
\bibitem{SE797030} user196574, \emph{A Hamiltonian acts simply on each state in some subspace. Can it be identified with a single simple operator on the subspace?}, Physics Stack Exchange,
question 797030, 12 January 2024, \url{https://physics.stackexchange.com/q/797030}.
\bibitem{PST} V.~Jandhyala, \emph{When a product state stays a product state}, preprint v2, 22 November 2026, Zenodo, \url{https://doi.org/10.5281/zenodo.24448298}.
\bibitem{KN} G.~Kempf and L.~Ness, The length of vectors in representation spaces, in \emph{Algebraic Geometry (Copenhagen 1978)}, Lecture Notes in Mathematics 732, Springer, 1979, 233--243.
\bibitem{FW} C.~Franks and M.~Walter, \emph{Minimal length in an orbit closure as a semiclassical limit}, arXiv:2004.14872v2, 24 October 2022.
\bibitem{Johnston} N.~Johnston, \emph{Characterizing operations preserving separability measures via linear preserver problems}, arXiv:1008.3633v2, 31 May 2011.
\bibitem{Westwick} R.~Westwick, Transformations on tensor spaces, \emph{Pacific J. Math.} 23 (1967), 613--620.
\end{thebibliography}
\end{document}